\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=26mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor,booktabs,array,tikz}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{muted}{HTML}{494949}
\hypersetup{pdftitle={The price of ranking worlds},
pdfauthor={Mack Grenfell},
pdfsubject={A complete, machine-checked map of thirteen principles in population ethics},
linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\color{muted}\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -1ex minus -.2ex}
{1.25ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\at}[2]{#1{\cdot}[#2]}
\newcommand{\good}{\succcurlyeq}
\newcommand{\better}{\succ}
\newcommand{\pr}[1]{\textup{\textsf{#1}}}
\newcommand{\lean}[1]{\texttt{\small #1}}
\begin{document}
\thispagestyle{first}
\widowpenalty=9000\clubpenalty=9000
\begin{center}
{\fontsize{23}{27}\selectfont The price of ranking worlds\par}
\vspace{2.5mm}
{\itshape A complete, machine-checked map of thirteen principles in population ethics\par}
\vspace{4mm}
Mack Grenfell\\[1mm]
28 December 2026
\end{center}

\begin{abstract}\noindent
Take thirteen principles for comparing populations, among them Pareto, separability, mere addition and the avoidance of
the repugnant conclusion. Lifetime welfare takes integer values. We decide, for each of the $2^{13}$ sets of principles,
whether some complete and transitive ranking of all finite populations satisfies it. In a strict reading of the
principles there are exactly $26$ minimal inconsistent sets and $14$ maximal consistent ones, each realised by an explicit
ranking. In a loose reading the numbers are $27$ and $16$. In both, and in every reading in between, each ranking violates
at least three principles, and a ranking can violate only three in exactly five ways, the same five each time. The price depends on
the setting. If some lives are infinitely better or worse than others it falls from three to one. If incomparability is allowed and
the principles are read permissively it falls to zero, and it also does so if ``at least as good as'' need not be transitive.
All results are proved in Lean~4.
\end{abstract}

\section{The result}\label{sec:intro}
A \emph{population} is a finite multiset of integers, the lifetime welfare of its members, with $0$ neutral. Write
$\at nx$ for $n$ lives at level $x$, and $X+Y$ for the union of disjoint populations. A comparison $\good$ is a relation on
populations, read ``at least as good as'', and $X\better Y$ means $X\good Y$ and not $Y\good X$. A \emph{ranking} is a
comparison that is complete and transitive. Levels $1,2,3$ are \emph{barely good} and $-1,-2,-3$ \emph{mildly bad}.

Population ethics has many theorems saying that some short list of principles cannot be held
together~\cite{parfit,ng,huemer,arr2011,bbd}. Table~\ref{tab:principles} lists thirteen principles that appear in this
literature or are close to ones that do. We ask for the whole picture at once: exactly which sets can be held together?

\begin{theorem}[Same five]\label{thm:five}
Read each principle in the loose sense, the strict sense, or any sense between the two. Then every ranking violates at least
three of the thirteen. If it violates only three, they are one of
\[
\{\pr N,\pr Q,\pr U\},\quad \{\pr E,\pr U,\pr O\},\quad \{\pr N,\pr M,\pr X\},\quad \{\pr N,\pr M,\pr U\},\quad \{\pr E,\pr N,\pr U\},
\]
and each of these five triples is the full list of violations of some ranking.
\end{theorem}

We call the smallest number of principles that must be violated the \emph{price}. Here it is three. On each of the five cheapest
routes either equality (\pr E) or the limit on priority (\pr N) is lost, and so is either the claim that extra happy people do not
improve the world (\pr U) or both \pr M and \pr X.

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{128mm}@{}}
\toprule
\pr S & \emph{Separability.} $X+Z\good Y+Z$ if and only if $X\good Y$.\\
\pr P & \emph{Pareto} (anonymous). Same size, matched one to one, nobody worse off, not identical: better.\\
\pr E & \emph{Equality}~\cite{ng}. $\at nx\better B$ whenever $B$ has size $n$ and a smaller total.\\
\pr N & \emph{Limited priority}~\cite{arr2011}. For every level $z$ there are $y\ge3$, $u>y$ and $n>0$ with
 $\at nx+[z]+F\good B+[z{+}1]+F$ for all $x\ge u$, all $F$ and all $B$ of size $n$ within $[1,y]$. \emph{Strict:} for every $z$ and every $y\ge3$.\\
\pr M & \emph{Mere addition.} $X+[x]\good X$ for $x>0$.\\
\pr B & \emph{Bad lives hurt.} $X\better X+[x]$ for $x<0$.\\
\pr D & \emph{Non-sadism}~\cite{arr2011}. $X+Y\good X+Z$ if $Y\ne\emptyset$ is all positive and $Z\neq\emptyset$ all negative.\\
\pr Q & \emph{Quality.} For some $u>y\ge3$ and $n>0$, $\at nu\good B$ for every non-empty $B$ within $[1,y]$. \emph{Strict:} for some $u>y\ge3$ and every $n>0$, whenever $B$ has at least $n$ members.\\
\pr V & \emph{Quality with suffering.} As \pr Q, with $B+\at mx$ in place of $B$, for some $m>0$, $x<0$.\\
\pr U & \emph{No gain from addition.} $X\good X+[x]$ for $x>0$.\\
\pr O & \emph{No offsetting.} For some $x<0$, $X\good X+[x]+Y$ for all $X$ and all $Y$ with only positive levels.\\
\pr W & \emph{Terrible over mild.} For some $u<y\le-3$ and $n>0$, $B\good\at nu$ for every non-empty $B$ within $[y,-1]$. \emph{Strict:} as for \pr Q.\\
\pr X & \emph{Existence.} $Y\better\emptyset$ for some $Y$ with only positive levels. \emph{Strict:} $\at ry\better\emptyset$ for some $y>0$ and arbitrarily large $r$.\\
\bottomrule
\end{tabular}
\caption{The thirteen principles. \pr Q, \pr V and \pr W say that the Repugnant Conclusion, the Very Repugnant Conclusion and
the Reverse Repugnant Conclusion are avoided. \pr U is one half of the neutrality intuition. Where no strict sense is given the two agree.}
\label{tab:principles}
\end{table}

Two readings are needed because the literature is not uniform, and because a loose reading lets in cheap examples. For
instance, the loose \pr N only limits losses that end among barely good lives.

\paragraph{What is new.}
Most of the clashes below are known or are close variants of known ones. Searching for clashes by computer goes back to
Geist and Endriss~\cite{ge}, who found $84$ impossibility theorems about ranking sets of objects. In population ethics there
are three recent public projects. Two of them~\cite{sark,hiina} list minimal inconsistent and maximal consistent sets
of conditions over bounded domains. As their authors say, consistency there does not carry over to all populations. The
third~\cite{wn} gives comparisons of all populations for two particular sets of conditions. What we add is the other half for every
set at once, an explicit ranking of \emph{all} finite populations whenever there is no clash. With
it the list of clashes is provably complete, and results such as Theorem~\ref{thm:five} become possible. We have not found
Theorem~\ref{thm:five}, or a classification of this kind, elsewhere. We know Carlson~\cite{carlson98} only through its published extract and other authors' accounts.

\section{The two maps}\label{sec:maps}

\begin{theorem}[Strict map]\label{thm:strict}
In the strict sense, a set of principles is satisfied by some ranking if and only if it contains none of these $26$ sets:
\begin{center}\small
\begin{tabular}{@{}l@{\quad}l@{}}
addition & \pr{EMQ}\quad \pr{PMU}\quad \pr{EMU}\quad \pr{UX}\\[2pt]
offsetting & \pr{NDU} with \pr P, \pr E or \pr B;\quad \pr{NDO} with \pr P, \pr E or \pr B;\quad \pr{NMO} with \pr P or \pr E;\\
 & \pr{NMBU}\quad \pr{NMBO}\quad \pr{NUW} with \pr P or \pr E;\quad \pr{NOW} with \pr P or \pr E;\quad \pr{NOX}\\[2pt]
quality & \pr{ENDQ}\quad and \pr{SEN} with \pr{DV}, \pr{MV}, \pr{BW}, \pr{DW}, \pr{QW} or \pr{VW}
\end{tabular}
\end{center}
None of the $26$ contains another. The maximal satisfiable sets are the $14$ in Table~\ref{tab:theories}.
\end{theorem}

\begin{theorem}[Loose map]\label{thm:loose}
In the loose sense the same holds with $27$ sets. They are those of Theorem~\ref{thm:strict} with \pr{NOX} and \pr{ENDQ}
replaced by \pr{NMOX}, \pr{SNDOX} and \pr{SENDQ}. There are $16$ maximal satisfiable sets.
\end{theorem}

Several clashes come in pairs that differ only in \pr P and \pr E, so the number $26$ has no significance of its own. The
sets matter, and so does the fact that there are no others.

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{93mm}ll@{}}
\toprule
Compare by, in order & Violates & \\
\midrule
terrible; total & \pr{N\,Q\,U} & 3\\
excellent $+$ terrible; total & \pr{E\,U\,O} & 3\\
terrible; negative; fewer people; total & \pr{N\,M\,X} & 3\\
terrible; negative; total $-\,4\,\times$ size & \pr{N\,M\,U} & 3\\
terrible; excellent; total & \pr{E\,N\,U} & 3\\
\addlinespace
fewer people; total & \pr{M\,D\,W\,X} & 4\\
unpaid debt; total & \pr{S\,Q\,U\,O} & 4\\
terrible; negative & \pr{P\,E\,N\,X} & 4\\
nothing (all populations equally good) & \pr{P\,E\,B\,X} & 4\\
\addlinespace
total & \pr{Q\,V\,U\,O\,W} & 5\\
total $-\,3\,\times$ size & \pr{M\,D\,U\,O\,W} & 5\\
unpaid debt; total $-\,4\,\times$ size & \pr{S\,M\,D\,U\,O} & 5\\
fewer positive lives; excellent $+$ terrible; total & \pr{P\,E\,M\,D\,X} & 5\\
total $+\,4\,\times$ size & \pr{B\,D\,Q\,V\,U\,O} & 6\\
\bottomrule
\end{tabular}
\caption{Rankings for the strict map. Each compares two populations by the first score, and by the next in case of a tie. The
scores add up over people: \emph{terrible} is $\min(0,w+3)$, \emph{negative} is $\min(0,w)$, \emph{excellent} is $\max(0,w-3)$.
\emph{Unpaid debt} is $\min(0,\sum\text{excellent}+\sum\text{terrible})$, so excellent lives can pay off terrible ones but earn no credit beyond that.}
\label{tab:theories}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:five} from the maps]
For any two principles some loose clash avoids both, and for any three that are not one of the five triples some loose clash avoids
all three. This is a finite check on the list. A loose clash is also a clash in any stronger reading. The first five
rankings in Table~\ref{tab:theories} satisfy the other ten principles in the strict sense, so in any weaker one.
\end{proof}

\section{Why the clashes hold}\label{sec:clashes}
Each clash is a loop. Every step goes to a population at least as good as the last, and one step is strictly better, yet the
loop returns to its start. In the displays below, read from right to left. No proof uses completeness. We give the main steps and one example of each kind.

\begin{lemma}[Lifting]\label{lem:lift}
Assume a reflexive and transitive comparison satisfying \pr N. For any $m$ and any levels $z\le t$ there are $u\ge4$ and $k$ such that
$\at kx+\at mz+F\good \at k3+\at mt+F$ for all $x\ge u$ and all $F$. In the strict sense the same holds for $m=1$ with any
level $y\ge3$ in place of $3$ and $u>y$.
\end{lemma}
\begin{proof}
Apply \pr N once for each step of each life, adding up the numbers of people who fall and taking the largest threshold.
Those not yet involved are part of the background $F$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=3.4mm,y=4.6mm,line width=.5pt]
\newcommand{\world}[3]{\foreach \i in {1,...,#2}{\filldraw[fill=black!#3,draw=white,line width=.8pt] (\i-1,0) rectangle (\i,#1);}}
\begin{scope}[shift={(0,0)}]\world{2}{6}{38}\draw (-.4,0)--(6.4,0);\node[below] at (3,-.15){\small six at 2};\end{scope}
\begin{scope}[shift={(14,0)}]\world{5}{1}{72}\draw (-.4,0)--(1.4,0);\node[below] at (.5,-.15){\small one at 5};\end{scope}
\begin{scope}[shift={(23,0)}]\world{5}{1}{72}\begin{scope}[shift={(1,0)}]\world{1}{5}{22}\end{scope}\draw (-.4,0)--(6.4,0);\node[below] at (3,-.15){\small and five at 1};\end{scope}
\draw[->,>=latex] (7.4,1.2)--(12.8,1.2) node[midway,above]{\small no worse (\pr Q)};
\draw[->,>=latex] (16.2,1.2)--(22,1.2) node[midway,above]{\small no worse (\pr M)};
\draw[->,>=latex] (26,5.6) to[out=155,in=25] node[midway,above=3pt]{\small better (\pr E)} (3,2.6);
\end{tikzpicture}
\caption{A clash is a loop. Bars are people, and their height is lifetime welfare. Here a life at $5$ stands for the superb life in \pr Q.}
\label{fig:loop}
\end{figure}

\paragraph{Addition.} \pr{EMQ} is the mere addition paradox (Figure~\ref{fig:loop}). With $n,u$ from \pr Q and $N$ large,
\[
\at{(n{+}N)}2\better\at nu+\at N1\good\at nu\good\at{(n{+}N)}2
\]
by \pr E, \pr M and \pr Q.

\paragraph{Offsetting.} Suppose \pr U holds. Take $k,u$ from Lemma~\ref{lem:lift} with $m=1$, $z=-1$, $t=3$. Then
\[
[-1]\good\at ku+[-1]\good\at{(k{+}1)}3
\]
by \pr U and \pr N. A life of suffering is at least as good as many good ones. Most of the clashes in this group
come from this. With \pr P or \pr E the right side is better than $\at{(k{+}1)}1$, which by \pr D is at least as good as $[-1]$. With \pr O in place
of \pr U the added lives come with one very bad life, which is lifted as well.

\paragraph{Quality.} The strict clash \pr{ENDQ} needs no separability. Let $v$ be the level given by \pr Q. Lift one life from
$-1$ to $v$ while $k$ others fall from $u$ to $v$. For large $N$,
\[
\at{(k{+}N)}2\better\at ku+\at N1\good\at ku+[-1]\good\at{(k{+}1)}v\good\at{(k{+}N)}2
\]
by \pr E, \pr D, \pr N and \pr Q. The six clashes with \pr{SEN} have the same shape. The one with \pr B and \pr W uses a crowd of mildly bad lives. With $n,v$ from \pr W, and $k,u$ lifting $n$ lives from $v$ to $-1$, for large $K$
\begin{equation}\label{eq:bad}
\begin{aligned}
\at{(k{+}K)}{-1}&\better\at ku+\at K{-2}\good\at ku+\at nv\\
&\good\at k3+\at n{-1}\better\at{(k{+}n)}{-1}\good\at{(k{+}K)}{-1}
\end{aligned}
\end{equation}
by \pr E, \pr W with \pr S, \pr N, \pr E with \pr S, and \pr B. The Reverse Repugnant Conclusion was already studied in the
1990s~\cite{carlson98,bbdf}. Thomas~\cite{thomas} reports that Carlson derived it by adapting Ng's argument~\cite{ng} to bad lives. The route
through \pr N appears to be different.

\section{What the price depends on}\label{sec:price}
Theorem~\ref{thm:five} concerns complete and transitive comparisons on the integer scale. Changing the
scale or giving up transitivity lowers the price by itself. Giving up completeness lowers it only if the principles are reworded too.

\begin{theorem}[Infinitely better lives]\label{thm:scale}
Let levels be pairs $(a,b)$ of integers in lexicographic order, with small steps $(a,b)\to(a,b+1)$ and barely good levels
$(0,1),(0,2),(0,3)$. Comparing by $\sum\min(a,0)$, then $\sum a$, then $\sum b$ satisfies every principle except \pr U, in the
strict sense. On this scale too, \pr U and \pr X clash, even in the loose sense.
\end{theorem}

This is the known way round Arrhenius's theorems, through scales on which small steps do not add up to a large
one~\cite{thomas,carlson,thornley}. Here it takes the price from three to one. The scale has infinitely worse lives as well as
infinitely better ones. Thornley~\cite{thornley} argues that this way round closes again once outcomes are uncertain.

For comparisons that need not be complete there are two natural wordings of a principle. The \emph{demanding} one asks for a
verdict, as in Table~\ref{tab:principles}. The \emph{permissive} one only rules out the opposite verdict: \pr M becomes ``$X$ is
not better than $X+[x]$'', and similarly for \pr N, \pr D, \pr Q, \pr V, \pr U, \pr O and \pr W, while \pr X becomes ``$\emptyset$ is not at
least as good as every $Y$ with only positive levels''. The strict sense changes as in Table~\ref{tab:principles}. In a ranking the two wordings agree.

\begin{theorem}[Incomparability]\label{thm:incomplete}
Consider reflexive and transitive comparisons that need not be complete. The following hold in the loose and in the strict sense.
\begin{enumerate}\itemsep2pt
\item[\textup{(a)}] In the demanding wording the maps are unchanged. Incomparability does not help.
\item[\textup{(b)}] In the permissive wording, with \pr S, \pr P, \pr E and \pr B as before, all thirteen hold together.
\item[\textup{(c)}] In the permissive wording but with \pr N demanding, a set can be satisfied if and only if it does not
contain $\{\pr S,\pr E,\pr N,\pr B,\pr W\}$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) The clash proofs never use completeness. (b) Say that $X\good Y$ when both the third ranking in Table~\ref{tab:theories} and the
total say so. The total rules out the wrong verdict on \pr M, \pr D, \pr N and \pr X, and the other ranking on \pr Q, \pr V, \pr U, \pr O and \pr W.
(c) Reading \eqref{eq:bad} without its \pr W step gives $\at ku+\at nv\better\at ku+\at K{-2}$, hence $\at nv\better\at K{-2}$ by
\pr S, against even the permissive \pr W. The converse uses five comparisons, one for each principle that may be dropped.
\end{proof}

Part (b) is in the spirit of critical-range views~\cite{bbd,thornley22}, and it is cheap. A comparison that is silent often
enough is never wrong. Part (c) says where silence stops helping. If a large loss to many must outweigh a small gain to one, then
the paradoxes about good lives can still be avoided by incomparability and the one about bad lives cannot.

\begin{theorem}[Without transitivity]\label{thm:intrans}
There is a complete comparison that satisfies all thirteen principles in the demanding wording and the strict sense, and in which
$X\better Y$ implies that $X$ has the greater total. In particular there are no cycles of strict betterness, and every non-empty finite set of populations has a member that no other member is better than.
\end{theorem}
\begin{proof}
Let $X$ beat $Y$ if they have the same size and $X$ has the greater total, or if $Y$ is $X$ with bad lives added, or if $X$ is $Y$ with two or
more good lives added. Put $X\good Y$ when $Y$ does not beat $X$.
\end{proof}

This comparison satisfies Arrhenius's Maximality on finite sets~\cite[\S7]{arrtrans}. His impossibility theorem
also assumes Dominance Addition, which requires $[6]+[1]\better[5]$. Here these populations tie.
Improving the first life and adding the second are separate steps, and without transitivity their verdicts need not combine.
Our \pr U also applies one life at a time. For any number at once it would contradict \pr X directly.

\section{Where familiar views sit}\label{sec:views}
Say that a view is \emph{improvable} if some ranking satisfies every principle it satisfies and at least one more. This is
relative to our list and says nothing about how much each principle matters.

\begin{proposition}\label{prop:views}
Average utilitarianism, and the view that counts only total suffering, are improvable in both senses. Total
utilitarianism is not improvable in either. Critical-level utilitarianism with critical level $3$ is not improvable in the
strict sense. In the loose sense, every integer critical level of $2$ or more is improvable.
\end{proposition}

Averaging violates \pr S, \pr M, \pr B, \pr D, \pr U and \pr O. Comparing by unpaid debt and then by total $-\,4\,\times$ size violates only \pr S, \pr M, \pr D, \pr U and
\pr O. Counting only suffering violates \pr P, \pr E, \pr N, \pr W and \pr X, and putting terrible lives ahead of milder suffering repairs \pr W at no cost.
The verdict on critical levels changes with the reading, which is a reason not to rest much on any single one.

\section{Arrhenius's sixth theorem}\label{sec:sixth}
Arrhenius's sixth theorem, as stated in~\cite{arr2011}, says that no reflexive and transitive comparison satisfies five conditions. In our setting they read as follows.
\begin{itemize}\itemsep1pt\parskip0pt
\item \emph{Egalitarian Dominance.} $\at nx\better B$ if $B$ has size $n\ge1$ and everyone in $B$ is below $x$.
\item \emph{General Non-Extreme Priority.} The loose \pr N.
\item \emph{Non-Elitism.} If $y<x-1$ then for some $n\ge1$, $\at{(n{+}1)}{x{-}1}+D\good[x]+\at ny+D$ for all $D$ within $[y,x]$.
\item \emph{Weak Non-Sadism.} For some $x<0$ and $n\ge1$, $\at ky+C\good\at nx+C$ for all $y>0$, all $k$ and all $C$.
\item \emph{Weak Quality Addition.} For every $X$ there are $x<0$, $m\ge1$, $u>y\ge3$ and $n\ge1$ with $\at nz+X\good B+\at mx+X$ for all $z\ge u$ and
all $B$ within $[1,y]$.
\end{itemize}
We require $n\ge1$ in the first, which the original does not say. Thomas~\cite{thomas,thomasnote} found a gap in its proof and proved a corrected statement. Thornley~\cite{thornley}
states the repair as a stronger quality condition, in which $x$ and $m$ are chosen before $X$. Sarkisyan~\cite{sark}
gave a counterexample on a discrete scale to the theorem as stated.

\begin{theorem}\label{thm:sixth}
\textup{(a)} The repaired theorem holds for all reflexive and transitive comparisons, complete or not, and the quality condition is needed
only for backgrounds in which every life is positive.
\textup{(b)} For each condition in the repaired list there is a ranking that satisfies the other four.
\textup{(c)} The seventh ranking in Table~\ref{tab:theories} satisfies all five conditions as listed.
\end{theorem}

The repair is Thomas's and Thornley's, and (c) is a second example of what Sarkisyan showed. For (b), in order, the first ranking ties all populations. The next three compare by negative, excellent and total $-\,4\,\times$ size respectively, each breaking ties by total. The fifth compares by total alone. We have not found (b) stated elsewhere, though some of these examples are folklore.

\section{Limits}\label{sec:limits}
The results are about this list. Another list would give other counts, and splitting a principle in two can raise the price without any
change in the views. Adding a continuity principle would also change the map, for example one saying that for any number of lives at one bad level, enough lives one
step less bad are worse. By a chain of small steps it contradicts \pr W, which all five cheapest rankings satisfy. Populations are multisets, so views on which it matters who exists are not
covered. Welfare can be summed, which \pr E needs. Several of the rankings in Table~\ref{tab:theories} are there to show consistency. We do not
recommend them.

A proof cannot say which three principles to give up. It can say that there is no sixth way to give up only three, and that anyone who
ranks all populations on such a scale and claims to lose fewer than three has made a mistake.

\section{Verification and use of AI}\label{sec:check}
Every theorem and proposition here is proved in Lean~4 with Mathlib. The proofs contain no gaps and use only the axioms \lean{propext},
\lean{Classical.choice} and \lean{Quot.sound}. The two maps are \lean{strict\_map} and \lean{ranking\_map}, and Theorem~\ref{thm:five}
is \lean{same\_five}. The source archive includes the proofs in \lean{anc/lean/} and the axiom checks in \lean{Audit.lean}.

Lean checks that the formal statements follow. It does not check that they say what the principles mean.

The mathematics, the Lean proofs and the first draft were produced by Claude (Anthropic), directed by Mack Grenfell. A separate instance of the
model, given only the definitions and the claims, independently rederived the $27$ loose clashes and built its own ranking for each of the $16$ sets.
Another, acting as a referee, supplied the objections that led to the strict reading and to Theorem~\ref{thm:scale}. A third
recomputed both maps and compared the text with the Lean statements. Codex (OpenAI) checked the proofs and revised the text. No person has checked the
mathematics or the match between the formal and informal principles. The paper has not been peer reviewed.

\end{document}